\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=31mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Base}{\mathsf B}
\newcommand{\BaseZ}{\mathsf B_0}
\newcommand{\EA}{\mathsf{EA}}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\Ind}{\mathsf{Ind}_{\mathrm{set}}}
\newcommand{\PU}{\mathsf{PU}}
\newcommand{\UE}{\mathsf{UExt}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\IndLoc}{\mathsf{Ind}_{\mathrm{set,loc}}}
\newcommand{\ArLoc}{\theta_{A,\loc}^{\mathrm{rel}}}
\newcommand{\CoLoc}{\theta_{L,C,\loc}^{\mathrm{rel}}}
\newcommand{\LinLoc}{\theta_{L,\loc}^{\mathrm{rel}}}
\newcommand{\WOLoc}{\theta_{W,O,\loc}^{\mathrm{rel}}}
\newcommand{\WPLoc}{\theta_{W,P,\loc}^{\mathrm{rel}}}
\newcommand{\Pow}{\operatorname{Pow}}
\newcommand{\Bit}{\operatorname{Bit}}
\newcommand{\Top}{\operatorname{Top}}
\newcommand{\Mix}{\operatorname{Mix}}
\newcommand{\RefineProfile}{\operatorname{Ref}}
\newcommand{\Pa}[1]{\langle #1\rangle}
\newcommand{\Ar}{\theta_A^{\mathrm{rel}}}
\newcommand{\Co}{\theta_{L,C}^{\mathrm{rel}}}
\newcommand{\Lin}{\theta_L^{\mathrm{rel}}}
\newcommand{\WO}{\theta_{W,O}^{\mathrm{rel}}}
\newcommand{\WP}{\theta_{W,P}^{\mathrm{rel}}}
\newcommand{\SP}{\mathrm{SP}}
\newcommand{\CSP}{\mathrm{CSP}}

\newcommand{\calA}{\mathcal A}
\newcommand{\Def}{\operatorname{Def}}
\hypersetup{pdftitle={Arrow and Gibbard--Satterthwaite in Weak Arithmetic: Ultrafilters, Induction, and Separation},
  pdfauthor={Santiago Calderón Rodríguez},
  pdfsubject={Editorial manuscript, version 1.0}}
\allowdisplaybreaks[1]

\title{Arrow and Gibbard--Satterthwaite in Weak Arithmetic:\\[3pt]
       \large Ultrafilters, Induction, and Separation}
\author{Santiago Calder\'on Rodr\'iguez}
\date{3 December 2026 }

\begin{document}
\maketitle
\begin{abstract}
We characterize five relational dictatorship principles in a two-sorted theory with elementary arithmetic in the number sort and bounded comprehension in the set sort. Profiles and coalitions are coded by numbers, while welfare and choice rules are represented by sets. Relational Arrow and the linear coalitional form of Gibbard--Satterthwaite are equivalent to principality of the ultrafilters present in the set sort. The three individually strategyproof forms, for linear orders with surjectivity and for weak orders with either surjectivity or strict-unanimity Pareto, are each equivalent to bounded induction with set parameters. This induction principle decomposes into ultrafilter principality and a filter extension principle. Using Cohen forcing, we obtain a Henkin model with principality and failure of set induction, even with Peano arithmetic and full arithmetical comprehension. The separation holds with three alternatives and has a guarded version with \(I\Delta_0\) as the numerical base. The strengthened separating theory is conservative over Peano arithmetic for arithmetical sentences.
\end{abstract}


\section{Introduction}\label{sec:intro}

Arrow's theorem restricts the aggregation of preferences, and the Gibbard--Satterthwaite theorem restricts the selection of an alternative by strategic voting \cite{Arrow,Gibbard,Satterthwaite}. For finite electorates, each leads to a dictatorship conclusion under the corresponding hypotheses. In weak arithmetic the strength of such a conclusion can depend on the objects over which the dictatorship statement quantifies. This article studies a two-sorted setting in which a profile is an integer and a rule is a set of graph addresses. The distinction matters when the electorate is an internal interval in a nonstandard model.

For comparison, the companion papers \cite{CalderonArrow,CalderonGS} study number-coded tables. An entire welfare table, or an entire choice table, is then a number, and each query to the table is an arithmetical bit test. Their dictatorship theorems can be proved in elementary arithmetic. Here the graph of a rule belongs to a Henkin set sort. A query in a proof may therefore use a set parameter, and the numerical induction axioms of the base apply to formulas of the number language. The relation between these two kinds of query can itself be expressed by an induction principle.

Our number sort satisfies \(\EA=I\Delta_0(E)\), where \(E(i)=2^i\). The set sort satisfies bounded comprehension with number and set parameters, for bounded portions of the number domain. Write \(\Base\) for this base and \(\Ind\) for bounded induction with set parameters, formulated as induction for membership up to every numerical endpoint. For each electorate \([n]\), let \(\calA_n\) be the Boolean algebra of its number-coded masks. The sentence \(\PU\) says that every ultrafilter on \(\calA_n\) present in the set sort contains a singleton, for every \(n>0\). The sentence \(\UE\) says that every proper filter present in that sort has an ultrafilter extension in the same sort, on the same algebra.

Let \(\Ar\) stand for relational Arrow and \(\Co\) for linear Gibbard--Satterthwaite with coalitional strategyproofness. In \(\Lin\) the reports are linear and the rule is individually strategyproof and onto. For weak reports the individually strategyproof variants are \(\WO\), with surjectivity, and \(\WP\), with strict-unanimity Pareto. In the weak cases a choice dictator is required to rank the winner at least as high as every alternative.

\begin{theorem}[Main results]\label{th:main}
The following hold.
\begin{enumerate}
\item Over \(\Base\), \(\Ar\), \(\Co\), and \(\PU\) are equivalent. Each of \(\Lin,\WO,\WP\) is equivalent to \(\Ind\). The electoral statements in these equivalences may be restricted to exactly three alternatives.
\item Over \(\Base\), \(\Ind\) is equivalent to \(\PU\land\UE\).
\item There is a model with \(\PA\) in the number sort, comprehension for all formulas with only number quantifiers, and \(\PU+\neg\Ind\). The theory with these axioms is arithmetically conservative over \(\PA\).
\end{enumerate}
Consequently each of the three individual sentences is strictly stronger over \(\Base\) than each of the two equivalent sentences \(\Ar,\Co\). The separation holds with three alternatives and persists in the guarded versions over \(\BaseZ\), the corresponding base with number sort \(I\Delta_0\).
\end{theorem}

Part (1) has two different mechanisms. For Arrow, decisive coalitions constitute an ultrafilter, as in Kirman and Sondermann \cite{KirmanSondermann}. Eastaugh \cite[Theorem~4.4 and Lemma~5.3]{Eastaugh} develops the analysis over \(\mathsf{RCA}_0\) for indexed countable societies. Related ultrafilter representations for strategic choice go back to Pazner and Wesley \cite{PaznerWesley}. See the ultrafilter construction in \S~II of Discussion Paper~154 and its applications in \S~III \cite{PaznerWesleyDP154}. See also \cite{Mihara,RaoBasileBhaskara,EastaughLeeds}. Our structural characterization checks the profile and comprehension requirements in \(\Base\). It uses a fixed number of coalition changes to transport outcomes.

For the individual reversal, failure of set induction provides a bounded set with no last member. Choosing the least alternative whose selected top recurs cofinally on that set gives a rule immune to one-voter changes. On the ordinary infinite linear domain this is the construction of Pazner and Wesley \cite[\S~II]{PaznerWesleyDP154}. Here the set is available in the Henkin family, the domain consists of all valid internal profile codes, and the cofinality tests can be made by bounded comprehension. Three alternatives suffice. In the forward direction, induction with set parameters supplies the iteration through the voters for a transport of outcomes and for a refinement preserving the chosen alternative. This identifies the exact induction requirement for the three universal dictatorship sentences.

The decomposition in part (2) explains how the two levels come apart. A failure of induction produces a proper tail filter with no possible principal extension. \(\UE\) supplies an ultrafilter extension and \(\PU\) supplies its generator. Conversely, induction forces a proper filter to have a common voter throughout its masks.

For part (3) we use an auxiliary Cohen extension. The method combines the descending-chain argument on hyperfinite sets of Keisler, Kunen, Miller and Leth \cite[\S 2, Proposition~2.4]{KKML} with the exclusion of projective free ultrafilters in the Cohen model, as in Schilhan \cite[Corollary~3.6.5]{SchilhanThesis}. The construction turns a hypothetical nonprincipal ultrafilter definable over a saturated model of arithmetic with its standard cut into a projective free ultrafilter on \(\omega\). An internal code for a descending sequence, and then the complete arithmetic theory of a finite parameter tuple, allow the translation. The conclusion about the two-sorted theory in the ground universe follows by syntactic consistency and first-order completeness. The proof works with any consistent completion of \(\PA\).

The characterization of individual strategyproofness and the precise separation of universal sentences are the main claims. All implications about the strength of the electoral principles refer to the specified bases, codings and domain conditions. Sections~\ref{sec:base}--\ref{sec:extension} give the formal reductions. Section~\ref{sec:cohen} proves the model theorem and Section~\ref{sec:consequences} treats conservation and the guarded results.

\section{Weak Arithmetic and Relational Rules}\label{sec:base}

\subsection{Language and comprehension}

The number language is \(0,S,+,\cdot,<\), with \(1=S0\) and \(k+1=Sk\). The elementary arithmetic background has the usual axioms of Robinson arithmetic, with \(u<v\) defined by \(\exists r(v=u+Sr)\). With bounded numerical induction its models are discretely ordered nonnegative semirings. In the exponentiation language we add \(E\) with \(E(0)=1\) and \(E(k+1)=2E(k)\). \(\EA=I\Delta_0(E)\) includes induction for bounded formulas in this number language, with number parameters. A bounded number quantifier has the form \(\exists u<t\) or \(\forall u<t\), or the corresponding non-strict bound, with \(t\) a number term independent of the bound variable. In the two-sorted language we also have set equality and \(u\in X\). We call a formula \emph{bounded with set parameters} if its quantified variables are numbers, all bounded, and it may have number and set parameters. Throughout, \emph{arithmetical comprehension} means comprehension for formulas with only number quantifiers, allowing parameters of both sorts.

The theory \(\Base\) has \(\EA\) in the number sort, extensionality \(\forall X,Y[(\forall j(j\in X\leftrightarrow j\in Y))\to X=Y]\), and the universal closures of
\[
 \forall h\,\exists Y\,\forall j\,
 \big(j\in Y\ \leftrightarrow\ j<h\land\varphi(j,\bar u,\bar X)\big)
\]
for bounded \(\varphi\) with set parameters. By \(\BaseZ\) we mean the corresponding theory with number sort \(I\Delta_0\) and with \(E\) omitted. Its partial exponentiation graph \(\Pow(h,Z)\) is a bounded number formula, given in Appendix~\ref{app:pow}. A guarded assertion includes its exponentiation witness as a universally quantified parameter in the antecedent. In \(\Base\), \(Z=E(h)\) gives the same graph.

Our semantics is Henkin semantics. If \(M\) is the first sort, the second ranges over a specified family \(\mathcal S\) of subsets of \(M\), not necessarily the full power set. We use \([u]=\{i\in M:i<u\}\). An interval \([u]\) is finite internally, and it can be infinite externally. An external subset of it may be in \(\mathcal S\). A mask for \([u]\) is a number coding a subset by its bits. An available set \(X\in\mathcal S\) may lack a number code for its values on \([u]\). Conversely, the values of any mask on its interval determine an available subset by bounded comprehension.

\subsection{Numbers for profiles and coalitions}

For an available exponentiation witness write \(2^h\) for the value it supplies. A bit test, in either language, is
\[
 \Bit(v,j)\ \equiv\
 \exists e\le v\ \exists q\le v\ \exists r<e\
 [\Pow(j,e)\land v=(2q+1)e+r].
\]
When \(E\) is named we can instead take \(e=E(j)\) in the parity test. In particular, a bit at a power exceeding \(v\) is zero. A mask for \([n]\) is \(s<Q=2^n\). Inclusion, relative complement, intersection and union are computed by their bits. We use \(\triangle\) for symmetric difference of masks. The null mask is \(0\), the full mask \(Q-1\), and the singleton at \(i<n\) is \(2^i\). Menus of alternatives are masks in the same sense.

The electorate is \([n]\), \(n>0\), and the alternatives are \([m]\), \(m\ge3\). Put \(L=nm^2\) and \(b=2^L\). In a profile \(p<b\), the entry \(aR_i^p c\) is the bit at address \(im^2+am+c\). A valid weak profile has reflexive, total and transitive rows. Totality here means \(aR_i^p c\) or \(cR_i^p a\) for every pair. Linear profiles satisfy antisymmetry as well. We write \(a\succ_i^p c\) for \(aR_i^p c\) and \(\neg cR_i^p a\). A maximum of a row is an alternative weakly above every alternative in that row. The domain for each rule is the full class of valid codes of the relevant kind.

\begin{lemma}[Bounded bit coding]\label{lem:bits}
In either number language a bounded numerical prescription of the \(h\) bits of a code has a unique solution below \(Z\) whenever \(Z=2^h\) is available.
\end{lemma}

\begin{proof}
For a bounded number formula \(\rho(j)\) with fixed numerical parameters, use induction on \(k\le h\) on
\[
 \exists e\le Z\,\exists v<e\,\bigl(\Pow(k,e)\land
   \forall j<k(\Bit(v,j)\leftrightarrow \rho(j))\bigr).
\]
The base is \(v=0\), \(e=1\). At a successor the value is \(v\) or \(v+e\), depending on \(\rho(k)\). The addition leaves the earlier bits unchanged since \(2\cdot 2^j\) divides \(e\) for \(j<k\). The bit at \(k\) records this choice. For uniqueness at \(k+1\), the quotient by \(2^k\) gives the top bit and the remainder gives the lower bits. Induction on this uniqueness property works with the two candidate codes bounded by \(Z\). Appendix~\ref{app:pow} provides the power, order and divisibility laws used here in \(I\Delta_0\).
\end{proof}

A profile specified by a numerical comparison pattern is built by this lemma, applied to its \(L\) addresses. Comparisons on two or three named alternatives in an auxiliary profile can be completed by placing the remaining alternatives below the named ones and ordering those remaining by their numerical names. Several transformations will be used. For a nonempty menu \(S\), \(\Top_S(p)\) moves \(S\) above the other alternatives in every row, keeping both comparisons within each block. This can also be done in just the rows specified by a mask. For profiles \(p,q\) of the same kind, \(\Mix(p,q,k)\) takes rows \(i<k\) from \(q\) and the remaining rows from \(p\). Finally \(\RefineProfile(p)\) fixes every strict comparison and resolves each tie in favour of the lower numerical name. Validity follows from the respective order on blocks or the order within a row. For the bounded numerical graph of each profile operation, require \(h<b\) and impose the relevant bit prescription on \(h\). Similarly a Boolean operation on masks has a bounded numerical graph with the output bounded by the power for that mask length.

\subsection{Sets for rules and the dictatorship sentences}

Use the pairing function \(\Pa{u,v}=(u+v)^2+u\) and iterate it on the left for triples. The intervals \([w^2,w^2+w]\) for different values of \(w=u+v\) are disjoint, so pairing is injective in the base. For \(p<b\), \(a,c<m\), the pair addresses lie below \(P=(b+m+1)^2\) and the triple addresses below \(H=(P+m+1)^2\). A number \(p\) codes a valid profile in domain \(D\), for \(D=W,L\), if
\[
 G_D(p)\ \equiv\ p<b\ \land\ \forall i<n\,\operatorname{Ord}_D(R_i^p).
\]
Here the weak-order test on a binary relation \(R\) on \([m]\) is the conjunction
\begin{align*}
 \operatorname{Ord}_W(R)\ \equiv\ {}&
 \forall x<m\, R(x,x)
 \ \land\ \forall x,y<m\,(R(x,y)\lor R(y,x))\\
 &{}\land\ \forall x,y,z<m\,(R(x,y)\land R(y,z)\to R(x,z)).
\end{align*}
For \(\operatorname{Ord}_L(R)\) add
\(\forall x,y<m\,(R(x,y)\land R(y,x)\to x=y)\).
A string \(\forall x,y<m\) abbreviates successive bounded quantifiers. The notation \(\operatorname{Ord}_D(R)\) means substitution of a comparison predicate into these tests.

Put \(C_g(p,x)\equiv\Pa{p,x}\in g\) and \(W_F(p,x,y)\equiv\Pa{p,x,y}\in F\). The choice and welfare graph requirements are
\begin{align*}
 \operatorname{Choice}_D(g)
   &\equiv \forall p<b\,\bigl(G_D(p)\to
       \exists x<m\,[C_g(p,x)\land
         \forall y<m\,(C_g(p,y)\to y=x)]\bigr),\\
 \operatorname{Welfare}(F)
   &\equiv \forall p<b\,\bigl(G_W(p)\to
          \operatorname{Ord}_W(W_F(p,\cdot,\cdot))\bigr).
\end{align*}
The graph requirements license the expression \(g(p)=x\) as an abbreviation of \(C_g(p,x)\) on valid inputs. For \(F\) we write \(xF_p y\) for \(W_F(p,x,y)\). Comprehension can restrict each graph to valid addresses within its stated bound.

For the strategyproofness and Pareto tests let
\begin{align*}
 \operatorname{Same}_i(p,q)
   &\equiv \forall x,y<m\,(xR_i^p y\leftrightarrow xR_i^q y),\\
 \operatorname{Unan}(p,x,y)
   &\equiv \forall i<n\, (x\succ_i^p y).
\end{align*}
A choice graph is onto on \(D\) if
\(\operatorname{Onto}_D(g)\equiv\forall x<m\,\exists p<b\,(G_D(p)\land C_g(p,x))\).
The prohibition of strictly profitable deviations is expressed by
\begin{align*}
 \SP_D(g)\ \equiv\ \neg\exists p,q<b\,\exists i<n\,\exists x,y<m\ \bigl[
 &G_D(p)\land G_D(q)\land C_g(p,x)\land C_g(q,y)\\
 &{}\land \forall j<n\,(j\ne i\to\operatorname{Same}_j(p,q))\\
 &{}\land y\succ_i^p x
 \bigr],\\
 \CSP_L(g)\ \equiv\ \neg\exists p,q<b\,\exists s<Q\,\exists x,y<m\ \bigl[
 &G_L(p)\land G_L(q)\land s\ne 0\\
 &{}\land \forall i<n\,(\neg\Bit(s,i)\to\operatorname{Same}_i(p,q))\\
 &{}\land C_g(p,x)\land C_g(q,y)\\
 &{}\land \forall i<n\,(\Bit(s,i)\to y\succ_i^p x)
 \bigr].
\end{align*}
Strict improvement is evaluated at the true profile \(p\). In the coalitional clause it is required of every member of the nonempty mask.

The choice Pareto and dictatorship tests are
\begin{align*}
 \operatorname{Par}_D(g)&\equiv
     \forall p<b\,\forall x,y<m\,
      \bigl(G_D(p)\land\operatorname{Unan}(p,x,y)\to\neg C_g(p,y)\bigr),\\
 \operatorname{Dict}_D(g,d)&\equiv
     \forall p<b\,\forall x,y<m\,
      \bigl(G_D(p)\land C_g(p,x)\to xR_d^p y\bigr).
\end{align*}
In a linear row the maximum is unique. In a weak row any of its maxima is allowed.

For welfare write \(x\succ^{F_p} y\) for \(W_F(p,x,y)\land\neg W_F(p,y,x)\). The corresponding conditions are
\begin{align*}
 \operatorname{Par}_A(F)&\equiv \forall p<b\,\forall x,y<m\,
     \bigl(G_W(p)\land\operatorname{Unan}(p,x,y)\to x\succ^{F_p}y\bigr),\\
 \operatorname{Dict}_A(F,d)&\equiv \forall p<b\,\forall x,y<m\,
     \bigl(G_W(p)\land x\succ_d^p y\to x\succ^{F_p} y\bigr).
\end{align*}
Let \(J_{xy}(p,q)\) mean agreement on both bits of the pair, that is
\[
 \forall i<n\,\bigl[(xR_i^p y\leftrightarrow xR_i^q y)
                \land(yR_i^p x\leftrightarrow yR_i^q x)\bigr].
\]
The independence condition \(\operatorname{IIA}(F)\) is
\[
 \forall p,q<b\,\forall x,y<m\,\bigl(
    G_W(p)\land G_W(q)\land J_{xy}(p,q)\ \to\
    (W_F(p,x,y)\leftrightarrow W_F(q,x,y))\bigr).
\]
The instance with \(y,x\) exchanged gives equality of the other social bit.

The five universal sentences assert a dictator for every rule in the indicated class.
\[
\begin{array}{@{}llll@{}}
\toprule
\text{Sentence}&\text{Domain}&\text{Output}&\text{Conditions}\\
\midrule
\Ar&\text{weak}&\text{weak order}&\text{Pareto and IIA}\\
\Co&\text{linear}&\text{alternative}&\text{onto and }\CSP\\
\Lin&\text{linear}&\text{alternative}&\text{onto and }\SP\\
\WO&\text{weak}&\text{alternative}&\text{onto and }\SP\\
\WP&\text{weak}&\text{alternative}&\text{Pareto and }\SP\\
\bottomrule
\end{array}
\]
More explicitly, each sentence has the form
\[
 \forall n\,\forall m\,\forall G\,
   \bigl(n>0\land m\ge3\land\operatorname{Adm}(n,m,G)
       \ \to\ \exists d<n\,\operatorname{Dict}(G,d)\bigr).
\]
For Arrow conjoin \(\operatorname{Welfare}(G),\operatorname{Par}_A(G),\operatorname{IIA}(G)\) in the antecedent and use \(\operatorname{Dict}_A\) in the consequent. For a choice sentence conjoin \(\operatorname{Choice}_D(G)\) and the conditions in the table, and use \(\operatorname{Dict}_D\). The same existential \(d\) must witness all profiles. We also consider sentences with \(m=3\) fixed. Apart from the leading quantification over sizes and rules, the displayed conditions use number variables bounded by \(n,m,b,Q,P,H\) and coding terms in those parameters. In \(\BaseZ\) quantify also over \(b\) universally and add \(\Pow(nm^2,b)\) to the antecedent. Any expressions \(2^n\) and \(2^m\) used there can be replaced by their bounded graphs with witnesses \(\le b\).

\subsection{The three principles}

In the algebra \(\calA_n=[2^n]\), a proper filter contains the full mask, excludes \(0\), is upward closed under mask inclusion, and is closed under binary intersection. An ultrafilter decides each complementary pair, containing exactly one of each mask and its complement. The clauses for a filter or ultrafilter test the trace of the available set on \([2^n]\), which may also be taken as its whole support. The principle \(\PU\) asserts that every available ultrafilter on every \(\calA_n\) contains a singleton. If it contains the singleton at \(d\), then it consists, on its mask domain, of precisely the masks containing \(d\). The principle \(\UE\) asserts that every available proper filter on every \(\calA_n\) extends to an available ultrafilter on that same algebra. Their local versions carry the guard \(\Pow(n,Q)\).

The membership-induction sentence is
\[
 \Ind:\quad \forall X\,\forall N\,
 \bigl[(0\in X\land \forall k<N(k\in X\to k+1\in X))
            \ \to\ N\in X\bigr].
\]
The local version \(\IndLoc\) adds the guard \(\Pow(N,Z)\) to the antecedent. The truth values of any bounded formula with set parameters on \([N+1]\) form a set by bounded comprehension. Applying membership induction to that set proves the corresponding bounded induction instance. Conversely the formula \(k\in X\) is itself bounded. Thus the principle is equivalent to the full bounded scheme with set parameters, with the relevant guard in the local version.

\begin{proposition}[Coding bounded portions of sets]\label{prop:setcoding}
Over \(\Base\), \(\Ind\) is equivalent to the existence, for every \(X,h\), of a mask \(v<2^h\) such that \(\Bit(v,j)\leftrightarrow j\in X\) for all \(j<h\). The corresponding equivalence over \(\BaseZ\) uses the guard \(\Pow(h,Z)\).
\end{proposition}

\begin{proof}
With set induction the prefix construction in Lemma~\ref{lem:bits} applies with \(\rho(j)\) replaced by \(j\in X\), using the same bound. Conversely, to induce up to \(N\), code \(X\cap[N+1]\). Under the local guard the successor power exists by the recurrence for \(\Pow\). Replace the membership tests on the interval by the bits of that code and apply numerical induction.
\end{proof}

\begin{lemma}[Prefix induction]\label{lem:prefix}
Over \(\Base\), \(\Ind\) implies \(\PU\). The guarded implication holds over \(\BaseZ\).
\end{lemma}

\begin{proof}
For an available ultrafilter \(U\) let \(P_k=2^k-1\), the prefix mask, for \(k\le n\). We have \(P_0\notin U\) and \(P_n\in U\). If \(P_k\notin U\) implied \(P_{k+1}\notin U\) for every \(k<n\), induction with parameter \(U\) up to \(n\) would give \(P_n\notin U\). Therefore for some \(k<n\), both \(P_{k+1}\) and \(P_k^c\) belong to \(U\). Their intersection is \(2^k\). Under the local guard, both the induction endpoint and the bounded search for the prefix power use only \(\Pow(n,Q)\).
\end{proof}

\section{Individual Strategyproofness and Induction}\label{sec:individual}

\subsection{The reversal at three alternatives}

\begin{lemma}[A bounded cut]\label{lem:cut}
A failure of \(\Ind\) is equivalent to the availability of a nonempty initial segment \(C\) of some \([N]\), closed under successor and omitting \(N\). The same statement holds with the guard \(\Pow(N,Z)\) for the endpoint. A nonempty bounded available set without a maximum also yields such a segment by taking its downward closure.
\end{lemma}

\begin{proof}
If \(X,N\) witness failure, use the available set
\[
 C=\{k<N:\forall j\le k\,(j\in X)\}.
\]
It contains \(0\) since \(N>0\) and \(0\in X\). For \(k\in C\) we have \(k+1\in X\) by the successor premise. Since \(N\notin X\), it follows that \(k+1<N\) and \(k+1\in C\). The converse uses \(X=C\). More generally, the downward closure of an available \(D\subseteq[N]\) without a maximum is defined by \(\exists i<N(i\in D\land k\le i)\) on \([N]\). A larger member of \(D\) witnesses closure at a successor. These are bounded comprehensions.
\end{proof}

\begin{lemma}[Cofinal choice]\label{lem:cofinal}
From a cut as in Lemma~\ref{lem:cut} one obtains an individually strategyproof, onto, Pareto choice rule on the full weak domain with \(N\) voters and three alternatives. The rule and its linear restriction are both non-dictatorial.
\end{lemma}

\begin{proof}
For \(a\in[3]\) and valid \(p\), let \(t_i(p)\) be the least maximum of row \(i\), found by the three tests for being a maximum. Put
\[
 H_a(p)\ \equiv\ \forall k<N
 \bigl(k\in C\ \to\
   \exists i<N(i\in C\land i\ge k\land t_i(p)=a)\bigr).
\]
This says that \(a\) occurs as the selected maximum cofinally in \(C\). If all three tests failed, take their three failure thresholds \(k_0,k_1,k_2\in C\). Their maximum \(k\) belongs to \(C\). The alternative \(t_k(p)\) occurs at \(k\), contrary to the failure threshold for that alternative. This use of a maximum has fixed arity three. Choosing the least \(a\) passing the test gives a unique winner. Comprehension of pairs below \(P\) gives the graph.

A change in one row preserves every \(H_a\). For a changed index outside \(C\), the row never witnesses the test. If it is \(i\in C\), replace a threshold \(k\) by \(\max(k,i+1)\in C\). A witness past this threshold uses an unchanged row, in either direction. The same argument shows invariance under arbitrary changes off a tail of \(C\). The proof uses cofinality and also works with a nonempty bounded available set without a maximum, by choosing a larger threshold in that set.

An alternative wins on its unanimous profile with unique top, which gives surjectivity. If everyone strictly prefers \(x\) to \(y\), no selected maximum is \(y\), so \(y\) cannot win. For any candidate dictator \(d<N\), start with a unanimous linear profile having top \(0\) and give just \(d\) a row with top \(1\). The winner remains \(0\), establishing non-dictatorship in the linear restriction and on the full weak domain.
\end{proof}

This is the cofinal-top mechanism of Pazner and Wesley \cite[\S~II]{PaznerWesleyDP154} when the electorate is \(\omega\) and each top is unique. Its role here is a reversal. A failure of membership induction gives the set parameter for the rule, and the three cofinality tests define its graph in the bounded comprehension scheme.

\subsection{Transport and welfare from a linear rule}

The proof of sufficiency uses a binary revelation construction in the tradition of Gibbard and Satterthwaite \cite{Gibbard,Satterthwaite}. The following transport is the step that needs induction with the choice graph as parameter. We identify the induction requirement for use in the guarded version as well.

\begin{lemma}[Transport for linear reports]\label{lem:transport}
Assume \(\Ind\). For a linear, onto, individually strategyproof choice rule \(g\), the following hold.
\begin{enumerate}
\item If \(g(p)=x\) and \(x\succ_i^p y\) implies \(x\succ_i^q y\) for every \(i,y\), then \(g(q)=x\).
\item If all rows of \(p\) put a nonempty menu \(S\) above its complement, then \(g(p)\in S\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (1) pass from \(p\) to \(q\) via \(\Mix(p,q,k)\). If the winner changes from \(x\) to \(y\ne x\) at \(k+1\), strategyproofness for the old row \(k\), which is linear, requires \(x\succ_k^p y\). By hypothesis \(x\succ_k^q y\), so restoring the old row would yield a profitable deviation from the new profile. Use induction up to \(n\) on the assertion that the winner of \(\Mix(p,q,k)\) is \(x\). This is the bounded formula
\[
 \exists h<b\,(h=\Mix(p,q,k)\land g(h)=x).
\]
The argument is a bounded-iteration form of the strong positive association implication \cite{MullerSatterthwaite}.

For (2), choose a start profile \(q\) whose winner lies in \(S\), by surjectivity. Pass to \(p\) via \(\Mix(q,p,k)\). At a step starting with a winner in \(S\), a change to a winner outside \(S\) would permit voter \(k\), with the new row from \(p\), to restore the old row and regain the strictly preferred winner. The induction assertion is
\[
 \exists h<b\,\exists x<m\,(h=\Mix(q,p,k)\land x\in S\land g(h)=x).
\]
Membership in \(S\) in this formula is a bit test of the menu mask. Both matrices read the set parameter \(g\) and use only \(n\) as the induction endpoint.
\end{proof}

When the two properties hold, an elevated menu elects a member of the menu. Suppose \(g(\Top_S(p))=x\) and \(x\in T\subseteq S\). Every strict comparison of \(x\) in a row of \(\Top_S(p)\) is preserved in the same row of \(\Top_T(p)\). A rival in \(T\) has the same comparison with \(x\), and a rival outside \(T\) is below \(x\) after elevation. Lemma~\ref{lem:transport}(1) therefore gives \(g(\Top_T(p))=x\). For two elevations of the same pair with identical pair comparisons, all strict comparisons of the first winner are preserved, both within the pair and against all other alternatives. The same transport gives equality of winners.

Here is a formulation of the rest of the construction that also applies when a different argument supplies the binary tests. In this formulation, agreement on a pair means agreement in the individual rows of the linear input profiles.

\begin{lemma}[From binary tests to welfare]\label{lem:binary}
Let \(g\) be a choice rule on the linear domain. Suppose that its winners from profiles elevating menus belong to those menus, its binary tests depend only on agreement on the pair, and \(g(p)\) wins in the binary test against each other alternative at \(p\). Then bounded comprehension produces an Arrow welfare rule on the weak domain, with exactly the same dictator candidates as \(g\).
\end{lemma}

\begin{proof}
On linear input \(p\), put \(a\) strictly above \(c\ne a\) in the revealed order if \(a=g(\Top_{\{a,c\}}(p))\), and add the diagonal. The menu property gives an orientation of each pair. To see transitivity, elevate a triple \(\{a,c,d\}\). Its winner beats the other two in binary tests at that elevated profile by the last hypothesis. The pair comparisons within the triple are unchanged, so its winner also beats the other two in the tests at \(p\). Any orientation with \(a\) beating \(c\) and \(c\) beating \(d\) can therefore only have \(a\) as the triple winner. It follows that \(a\) beats \(d\). If all voters strictly prefer \(a\) to \(c\), the row tops in the elevated pair are all \(a\). Apply the menu property for \(\{a\}\) to get strict social Pareto. IIA follows from the binary test hypothesis.

On weak inputs use the same revealed order at \(\RefineProfile(p)\). This refinement preserves every strict comparison and resolves each pair by its two bits and the fixed names. Thus Pareto and IIA hold on the weak domain. For comprehension below \(H\), the refinement and elevation have unique numerically coded outputs bounded by \(b\), and every query to \(g\) is membership.

If \(d\) is a dictator for \(g\), the winner in an elevated pair is \(d\)'s preferred member of that pair. On weak inputs this reproduces \(d\)'s strict comparisons after refinement, so \(d\) is a welfare dictator. Conversely, for linear \(p\), its revealed order ranks \(g(p)\) above every rival. Since \(\RefineProfile(p)=p\), a welfare dictator cannot strictly prefer any rival at any such \(p\). Hence \(d\) is a choice dictator.
\end{proof}

For the rule of Lemma~\ref{lem:transport}, the preceding menu-contraction argument with \(S=[m]\) gives its required property for the original winner at any linear \(p\). Thus Lemma~\ref{lem:binary} applies.

\subsection{Refinement preserving a weak-domain winner}

\begin{lemma}[Restriction to linear reports]\label{lem:weak}
Assume \(\Ind\). Let \(g\) be individually strategyproof on all weak profiles. Every winner occurs at some linear profile. Moreover, the dictators of the linear restriction are precisely the weak choice dictators of \(g\).
\end{lemma}

\begin{proof}
Fix a weak \(p\) with winner \(x\). Refine its rows to a linear profile \(q\) by moving \(x\) to the first place within its own indifference class in each row, keeping all strict comparisons and using the numerical priority within the remaining ties. This is a numerical prescription using \(p,x\) as parameters. Change one row at a time, keeping \(x\) as winner by induction up to \(n\) on \(g(\Mix(p,q,k))=x\), with the bounded reading of this formula from Lemma~\ref{lem:transport}.

At an intermediate step let \(y\ne x\) be a hypothetical new winner. Strategyproofness for the unrevised row \(i\) implies \(xR_i^p y\), since the alternative would be \(y\succ_i^p x\). In the refined row \(i\), \(x\) is strictly above \(y\), either because of the original strict comparison or by its priority within its tie. This makes a deviation to the old row profitable when the refined row is true. It follows that \(g(q)=x\).

If \(d\) dictates the linear restriction and a weak \(p\) has a winner \(x\) with some \(y\succ_d^p x\), its winner-preserving refinement would keep the strict comparison and the winner, a contradiction. The other direction is restriction. In particular, onto on the weak domain gives onto on the linear domain. The weak Pareto premise itself gives onto by unanimous profiles with unique top.
\end{proof}

\begin{theorem}[Individual characterizations]\label{th:individual}
Over \(\Base\), each of \(\Lin,\WO,\WP\) is equivalent to \(\Ind\), and the same is true when the electoral sentences are restricted to exactly three alternatives.
\end{theorem}

\begin{proof}
Lemmas~\ref{lem:cut} and \ref{lem:cofinal} give all three reversals at \(m=3\). For sufficiency, \(\Ind\) gives \(\PU\) by Lemma~\ref{lem:prefix}. The Arrow construction in Lemma~\ref{lem:arrow}, proved independently in Section~\ref{sec:ultrafilters}, makes every Arrow rule dictatorial under \(\PU\). Lemmas~\ref{lem:transport} and \ref{lem:binary} then give the linear conclusion for every \(m\ge3\). For the weak variants, Lemma~\ref{lem:weak} supplies surjectivity of the linear restriction and carries its dictator to the weak domain. All forward arguments can be used with \(m=3\).
\end{proof}

\subsection{Two failures of transport}

\begin{example}[Coalitional and revealed-order failures]\label{ex:failures}
For the cofinal rule on the cut of Lemma~\ref{lem:cut}, both parities are cofinal, since for every \(k\in C\) both \(k\) and \(k+1\) belong to \(C\). First give the even voters top \(1\) and the odd voters order \(2>0>1\). The winner is \(1\), the smaller of \(1,2\). The mask of odd voters can switch its top to \(0\), making \(0\) the winner. Each of its members strictly prefers \(0\) to \(1\) in the original profile. This is a coded coalitional manipulation of an individually strategyproof rule.

Next give the even voters \(2>0>1\) and the odd voters \(1>2>0\). The top choices in the elevated pair \(\{0,1\}\) are \(0\) and \(1\), so its winner is \(0\). In \(\{1,2\}\) they are \(2\) and \(1\), so its winner is \(1\). In \(\{2,0\}\) both are \(2\). The revealed comparisons therefore cycle. Each profile is specified by a numerical parity test. The examples concern the properties of a single rule and its binary tests. The separation of universal sentences also requires a model in which the coalitional dictatorship conclusion holds for every admissible rule. Corollary~\ref{cor:strict} supplies that model.
\end{example}

\section{Ultrafilters and Coalitional Principles}\label{sec:ultrafilters}

\subsection{Decisive coalitions for Arrow}

\begin{lemma}[Arrow and winning masks]\label{lem:arrow}
Over \(\Base\), the polarized winning masks of an Arrow welfare rule form an available ultrafilter. Its singleton members correspond exactly to the welfare dictators of the rule. Conversely an available ultrafilter induces an Arrow welfare rule with the same singleton-dictator correspondence.
\end{lemma}

\begin{proof}
Given distinct \(x,y\), call a profile polarized for \(S,x,y\) if exactly the voters in \(S\) have \(x>y\) and all voters outside \(S\) have \(y>x\). Let \(W_{xy}(S)\) mean that the social comparison is strictly \(x>y\) in such a profile. By IIA we can use any one numerically specified such profile to test this statement. In the following profiles, \(>\) in a row is strict. Unnamed alternatives are completed as in Section~\ref{sec:base}.

First, polarized comparisons are socially strict. Suppose the social weak comparison is \(x\) at least as high as \(y\) on the given polarized pair. Choose \(z\) distinct from \(x,y\). Use \(x>y>z\) in \(S\) and \(y>z>x\) outside \(S\). The comparison \(y>z\) is socially strict by Pareto, so \(x>z\) socially. Now use \(x>z>y\) in \(S\) and \(z>y>x\) outside. IIA preserves the strict \(x>z\) and Pareto gives \(z>y\). Thus \(x>y\) is strict and transfers to the original pair. Totality and exchanging \(x,y\) cover the other direction.

The same two-endpoint argument makes the winning mask independent of the names. If \(W_{xy}(S)\), then the first profile of the previous paragraph gives \(W_{xz}(S)\). The profile with \(z>x>y\) in \(S\) and \(y>z>x\) outside gives \(W_{zy}(S)\) by Pareto for \(z>x\). These two substitutions of an endpoint by a third name reach any ordered pair of different names. For the reversed pair one can use \((x,y),(x,z),(y,z),(y,x)\). For a target \((u,v)\) with \(u\notin\{x,y\}\), first replace \(x\) by \(u\), then \(y\) by \(v\) if necessary. When \(u=y\) and \(v\ne x\), first replace \(y\) by \(v\). A target with \(u=x\) needs just the second endpoint substitution when \(v\ne y\). These are fixed-length arguments.

Define \(U\) by the test \(W_{01}(S)\) on masks \(S<Q\). Its graph as a set of masks exists by bounded comprehension, using the arithmetic construction of the test profile and membership in \(F\). The full mask belongs by Pareto; the empty mask does not. Exactly one of each pair of complementary masks belongs to \(U\), by strictness on polarized profiles and independence of the names.

For upward closure, if \(S\subseteq T\) and \(S\in U\), use the rows \(x>y>z,\ y>x>z,\ y>z>x\) in \(S,T\setminus S,T^c\), respectively. The social stricts \(x>y\) and \(y>z\) follow from \(S\in U\) and Pareto, and the support of \(x>z\) is exactly \(T\). Thus \(T\) wins. For intersection use
\[
 \begin{array}{c|cccc}
 & S\cap T&S\setminus T&T\setminus S&(S\cup T)^c\\ \hline
 \text{row}&x>y>z&z>x>y&y>z>x&z>y>x .
 \end{array}
\]
The supports of \(x>y,\ y>z,\ x>z\) are \(S,T,S\cap T\). All three pairs are polarized. Transitivity gives closure.

Suppose that the singleton at \(d\) is winning and \(x\succ_d^p y\) in an arbitrary weak profile. Set \(x>z>y\) in row \(d\). In other rows place \(z\) above \(x,y\), preserving their comparisons from \(p\), including ties. The auxiliary comparison \(x>z\) is won by the singleton and \(z>y\) is unanimous. IIA returns the strict social \(x>y\) to \(p\). Conversely a dictator \(d\) makes its singleton win by the corresponding test profile.

For the reverse construction take an available ultrafilter \(U\). Given \(p,a,c\), form the numerical mask \(S_{ac}(p)\) of voters satisfying \(aR_i^p c\). Set \(aF_p c\) precisely if \(S_{ac}(p)\in U\). Comprehension below \(H\) gives the rule. Reflexivity uses the full mask. Totality follows because \(S_{ac}(p)\cup S_{ca}(p)\) is full. If both were absent, both complements would belong and their intersection would be empty. Transitivity uses \(S_{ac}(p)\cap S_{cd}(p)\subseteq S_{ad}(p)\). Strict Pareto uses the full and empty masks, and IIA holds by the dependence on the two pair supports. For a principal \(U\) at \(d\), \(F_p\) reproduces row \(d\). Every dictator of \(F\) yields its singleton by a polarized test, since the extracted \(U\) for this \(F\) is the original one.
\end{proof}

This is the decisive-coalition construction of Kirman and Sondermann in the present representation. Dictatorship is about strict comparisons, which allows a general weak Arrow rule to break ties of its dictator. The ultrafilter-to-welfare map is a construction of a witness with the stated correspondence.

\subsection{Coalitional transport}

\begin{lemma}[Binary tests under coalitional strategyproofness]\label{lem:coalitional}
A linear, onto, coalitionally strategyproof choice rule satisfies the hypotheses of Lemma~\ref{lem:binary} over \(\Base\).
\end{lemma}

\begin{proof}
Suppose every row puts a nonempty menu \(S\) above all alternatives outside \(S\). If the winner lies outside \(S\), use an onto witness electing a member of \(S\) as a report by the grand coalition. Every member would strictly improve. This proves the menu property.

Let \(g(p)=x\) and let \(y\ne x\). Let \(D\) be the mask of voters preferring \(y\) to \(x\) at \(p\). First raise the pair \(\{x,y\}\) in just the rows in \(D\), obtaining \(q\). If \(D\) is empty, \(q=p\). If \(g(q)=y\), the members of \(D\) profit from \(p\) to \(q\). If \(g(q)\) is a third alternative, those members prefer \(x\) to it in \(q\) and profit by returning to \(p\). Hence \(g(q)=x\). Now raise the pair in the complementary rows, obtaining \(r=\Top_{\{x,y\}}(p)\). Its winner lies in the pair. If that winner is \(y\), the complementary coalition, when nonempty, could return to \(q\) and each of its members would recover \(x\), which it strictly prefers in \(r\). An empty complementary coalition makes \(q=r\). Thus \(g(r)=x\), as required for the original winner property.

For pair independence, take two elevated profiles for a pair \(\{a,c\}\) in which the comparisons within the pair agree. Change first the rows preferring \(a\) to \(c\) and then the rows preferring \(c\) to \(a\), keeping the pair elevated. The two groups and the intermediate profile are numerically coded. At either step all changing members of the corresponding coalition share the same strict preference on the pair at both endpoints. If the winner changes, the coalition profits in one direction of that step. If the coalition is empty, there is no change of profile. Hence the endpoints have the same winner.

These arguments use only two changes at a time and bounded numerical code construction, with individual strategyproofness replaced by the specified quantification over masks. Lemma~\ref{lem:binary} uses the resulting properties without an induction along the voters.
\end{proof}

\begin{theorem}[Structural characterizations]\label{th:structural}
Over \(\Base\),
\[
 \Ar\ \longleftrightarrow\ \PU\ \longleftrightarrow\ \Co .
\]
The two electoral sentences may be restricted to exactly three alternatives.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:arrow} gives the first equivalence. An available ultrafilter yields a rule already at \(m=3\), whereas any admissible Arrow graph yields an available ultrafilter on its electorate for all \(m\ge3\). Lemmas~\ref{lem:coalitional} and \ref{lem:binary} give \(\Ar\to\Co\): the dictator of the derived welfare rule dictates the original choice rule. This argument works for fixed \(m=3\) as well.

For the other implication take an available ultrafilter \(U\) on \(\calA_n\), and take \(m=3\). In a valid linear profile the three masks of unique tops partition the full mask. At most one can belong to \(U\), since the masks are pairwise disjoint. At least one belongs, since the intersection of three complements would otherwise place the empty mask in \(U\). Choose the alternative whose top mask belongs to \(U\). Its graph is given by bounded comprehension, using the bit prescriptions for the masks. Unanimity gives onto.

If a purported manipulation changes the winner from \(x\) to \(y\), \(x\ne y\), the winning old \(x\)-mask and new \(y\)-mask intersect in a nonempty mask in \(U\). Some voter lies in the intersection, since a mask with all bits zero is empty. This voter's unique top changed, so the voter belongs to the manipulating mask. The voter's original top is \(x\), which precludes strict improvement. This proves \(\CSP\).

If \(d\) dictates the rule, consider the linear profile in which \(d\) alone has top \(1\) and everyone else has top \(0\). This profile elects \(1\), placing the singleton of \(d\) in \(U\). Conversely a singleton in \(U\) makes the choice rule select that voter's top at every profile. Thus \(\Co\) at \(m=3\) gives \(\PU\), and so do the unrestricted sentences.
\end{proof}

\section{Filter Extension and the Decomposition of Induction}\label{sec:extension}

\begin{lemma}[The available tail filter]\label{lem:tail}
A cut \(C\subseteq[N]\) as in Lemma~\ref{lem:cut} gives an available proper filter on \(\calA_N\) whose ultrafilter extensions contain no singleton. The construction needs the power \(Q=2^N\) for this algebra.
\end{lemma}

\begin{proof}
On the mask domain put
\[
 s\in T_C\quad\Longleftrightarrow\quad
 \exists k<N\bigl(k\in C\land
  \forall i<N((i\in C\land k\le i)\to\Bit(s,i))\bigr).
\]
By comprehension below \(Q\), \(T_C\) is available. The full mask is in \(T_C\). Each tail contains its threshold, so the empty mask is excluded. A supermask of a member contains the same tail. The intersection of two members contains the tail associated with the greater of their two thresholds. The complement of the singleton at \(d\in C\) contains the tail from \(d+1\). If \(d\notin C\), its complement contains all of \(C\), hence the tail from \(0\). The filter thus contains the complement of every singleton.
\end{proof}

\begin{lemma}[Common voter]\label{lem:common}
Assume \(\Ind\). Every available proper filter on \(\calA_n\) has a voter contained in all its masks, and hence has an available principal ultrafilter extension. The same argument holds under the local guard and local induction.
\end{lemma}

\begin{proof}
Suppose for each \(i<n\) there is a mask in \(T\) omitting \(i\). Induce up to \(n\) on
\[
 \exists s<Q\bigl(s\in T\land\forall i<k\,\neg\Bit(s,i)\bigr).
\]
At \(k=0\) take the full mask. At the step intersect the current witness with a member of \(T\) omitting \(k\). At \(n\) the only possible witness is the empty mask, contradicting propriety. A common voter \(d\) defines the ultrafilter \(\{s<Q:\Bit(s,d)\}\) by bounded comprehension. The induction uses the endpoint \(n\), while \(Q\) only bounds the mask variable. This proof needs no list of \(Q\) masks and no power at exponent \(Q\).
\end{proof}

\begin{theorem}[Decomposition]\label{th:decomp}
Over \(\Base\),
\[
 \Ind\ \longleftrightarrow\ (\PU\land\UE).
\]
Over \(\Base+\UE\) all five electoral sentences, \(\PU\) and \(\Ind\) are equivalent. These equivalences also hold for the electoral sentences restricted to exactly three alternatives.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:prefix} gives \(\PU\) from \(\Ind\), and Lemma~\ref{lem:common} gives \(\UE\). Conversely, under \(\neg\Ind\), Lemmas~\ref{lem:cut} and \ref{lem:tail} give a proper filter whose extensions all lack singletons. The existence of such an extension and the principality of every available extension are incompatible. The electoral consequences follow by Theorems~\ref{th:individual} and \ref{th:structural}.
\end{proof}

The two conjuncts govern different parts of the argument. Principality restricts the ultrafilters already available. Extension supplies an ultrafilter to which that restriction can be applied. The tail filter uses only the cut and bounded comprehension, so its presence is compatible with principality when it has no available ultrafilter extension. We now construct a model of precisely this situation.

\section{The Separation Theorem}\label{sec:cohen}

We work in \(\mathsf{ZFC}\). Write \(\mathcal T\) for the two-sorted theory consisting of numerical \(\PA\), extensionality, arithmetical comprehension, \(\PU\), and \(\neg\Ind\). Exponentiation may be named by its definition in \(\PA\). The comprehension in \(\mathcal T\) allows all number quantifiers, set parameters, and an unrestricted support in the number sort. The comprehension and induction schemes are indexed by finite formula strings in this countable two-sorted first-order language.

The argument has three levels. Set forcing is carried out in the set-theoretic metatheory. In the extension we work with a model of arithmetic and its external standard cut. The two-sorted theory is interpreted by taking available subsets from that pair. The resulting existence statement is then proved in the ground universe.

\begin{theorem}[Separation]\label{th:separation}
The theory \(\mathcal T\) has a model. In particular \(\Base+\PU+\neg\Ind\) has a model and \(\Base\nvdash\PU\to\Ind\).
\end{theorem}

The proof proceeds in a Cohen extension \(W=V[G]\). We first record the relevant forcing fact and then construct the two-sorted structure there. The assertion about \(\mathcal T\) in \(V\) will follow by first-order completeness. We use set forcing and the forcing theorem, so the notation \(V[G]\) can be read as reasoning under the assertion forced by the top condition. The metatheory does not require a countable transitive model of \(\mathsf{ZFC}\).

\subsection{A Cohen extension}

\begin{proposition}[Cohen exclusion]\label{prop:cohen-exclusion}
In the extension by \(\operatorname{Add}(\omega,\omega_1^V)\), there is no free ultrafilter on \(\omega\) projectively definable with a real parameter.
\end{proposition}

\begin{proof}
The conditions are finite partial functions from \(\omega_1^V\times\omega\) to \(2\), ordered by extension. By the delta-system lemma, any uncountable family of conditions has two whose domains form part of a delta system and whose values agree on its root. Hence this forcing has the countable chain condition. A name for a real depends on countably many coordinates, namely the ones used by countably many antichains deciding its individual bits.

Let \(r\) be a real parameter of a proposed projective definition \(\Phi(r,X)\). Factor off a countable set of coordinates supporting \(r\). Over the intermediate extension the remaining coordinates are again Cohen, and \(r\) is fixed. Let \(\dot c\) name the subset of \(\omega\) on a fresh coordinate. If the definition in the final extension gave a free ultrafilter, a condition \(p\) in the residual generic would force that assertion and decide \(\Phi(r,\dot c)\). Flip every bit of the fresh coordinate outside the finite domain specified there by \(p\). This is an automorphism of the tail forcing that fixes \(r\) and \(p\). It carries \(\dot c\) to a name equal to its complement modulo a finite set. Thus \(p\) forces the same membership value for both names. A free ultrafilter is invariant under finite differences and takes opposite membership values on complements. The contradiction applies for either decision of \(\Phi\). The argument takes place in the residual forcing language with the fixed real parameter. It uses no projective absoluteness between \(V\) and \(W\).
\end{proof}

This is the Cohen case of the projective-ultrafilter exclusion discussed by Schilhan \cite[Corollary~3.6.5]{SchilhanThesis}. The support argument applies to every real in the final extension.

\subsection{Saturation and truth over the standard cut}

In \(W\) choose a nonstandard \(M\models\PA\) saturated over countable sets of number parameters. The construction is available for any consistent complete arithmetical theory \(T\supseteq\PA\). First use compactness on \(T\) with a constant required to exceed every standard numeral. Start with a model of size at most \(\lambda=2^{\aleph_0}\) and form an elementary chain of length \(\omega_1\). At a successor stage there are at most \(\lambda^{\aleph_0}=\lambda\) countable parameter sets and types to realize. Use the elementary diagram with a new tuple of constants for each type. Finite satisfiability follows by choosing witnesses independently for finitely many finite parts. By compactness and downward L\"owenheim--Skolem the extension may have size at most \(\lambda\). Take elementary unions at limits. Any countable set of parameters of the final union occurs at one stage, by regularity of \(\omega_1\), so the union has the required saturation. All cardinalities and types in this argument are taken in \(W\).

Let \(C=\{\bar k^M:k\in\omega^W\}\) be the standard cut. For finite \(\bar a\) from \(M\) let \(T_{\bar a}=\operatorname{Th}(M,\bar a)\), the complete theory in the number language with constants for the tuple. This theory is a real even if the domain of \(M\) is uncountable. For a fixed finite list of variables use the space of complete number types over \(T_{\bar a}\), coding a type by its decisions of an enumeration of formulas. Being a type is a closed condition in Cantor space, since total decision and absence of finite inconsistency are closed requirements in that coding. A formula defines a clopen subspace and basic clopens are given by formulas. A clopen is a finite union of basic clopens by compactness.

\begin{lemma}[Truth from arithmetic types]\label{lem:types}
In a model realizing all arithmetic types over finite parameter sets, the truth of a fixed formula \(\psi(\bar u,\bar a,C)\) in \((M,C)\) at a tuple \(\bar u\) is a projective predicate of \(T_{\bar a}\) and the arithmetic type of \(\bar u\) over \(\bar a\).
\end{lemma}

\begin{proof}
Define a predicate \(P_\psi(T_{\bar a},p)\) by recursion on the fixed, finite syntax. Arithmetic atoms are read in the type. The atom \(C(t)\) is read as \(\exists k\in\omega\,((t=\bar k)\in p)\). Boolean operations act on the resulting predicates. For \(\exists y\,\varphi(\bar u,y)\), ask for a complete arithmetic type \(q\) in \((\bar u,y)\) extending \(p\) and satisfying \(P_\varphi(T_{\bar a},q)\).

For the quantified step, if \(\bar u\) realizes \(p\), every finite part \(\Delta(\bar u,y)\) of \(q\) has a witness over that \emph{same} \(\bar u\), because \(\exists y\bigwedge\Delta(\bar u,y)\) belongs to \(p\). Saturation over the finite tuple \((\bar a,\bar u)\) realizes the full extension. Conversely a witness in \(M\) gives the corresponding type. The recursion therefore computes truth in the pair. Type correctness, restriction of a type, and the test on standard numerals are arithmetic in the real codes. Each extension step quantifies over one real. A fixed finite syntax therefore gives a projective predicate with \(T_{\bar a}\) as its real parameter.
\end{proof}

\subsection{A descending family of winning masks}

On \(\calA_n\), call a mask winning if it is in the ultrafilter under discussion, and losing otherwise. Suppose for a contradiction that \(U\) is an ultrafilter on \(\calA_n\), definable with number parameters in \((M,C)\), and containing no singleton. The value \(n\) must be nonstandard, since for standard positive \(n\) binary closure and complementation give a singleton by a finite argument. Include \(n\) in a defining tuple \(\bar a\) for \(U\) and write \(Q=2^n\). In the compact space \(X\) of types containing \(s<Q\) over this tuple, all types are realized by saturation and winning status is constant on realizers by Lemma~\ref{lem:types}.

\begin{lemma}[Descending masks]\label{lem:descending}
Under this assumption on \(U\), there is an external sequence \((A_j)_{j\in\omega}\) of decreasing winning masks, with \(A_0\) the full mask, such that no winning mask is a submask of them all.
\end{lemma}

\begin{proof}
For every arithmetic \(\beta(s,\bar a)\) let its upward closure among masks be given by
\[
 C_\beta(y)\ \equiv\ \exists z<Q\,(\beta(z,\bar a)\land z\subseteq y),
 \qquad y<Q .
\]
Choose a losing member \(L_\beta\) of \(C_\beta\) if it has one, and otherwise put \(L_\beta=0\). This is a countable choice in \(W\). Suppose some winning \(b\) were disjoint from every \(L_\beta\). The losing mask \(Y=b^c\) then contains all of them. Fix any winning type \(p_0\) in \(X\). If \(Y\) belonged to \(C_\beta\) for every finite conjunction \(\beta\) from \(p_0\), the type \(p_0(z)\) with the additional requirement \(z\subseteq Y\) would be finitely satisfiable over \((\bar a,Y)\). Saturation would yield a winning submask of \(Y\), contrary to upward closure of \(U\).

Consequently for each winning type there is a conjunction \(\beta\in p_0\) with \(\neg C_\beta(Y)\). Its upward closure \(C_\beta\) consists of winning masks, since otherwise \(L_\beta\subseteq Y\) would imply \(C_\beta(Y)\). In particular \(\beta\) gives a basic clopen neighbourhood of \(p_0\) consisting of winning types. The set of winning types is open. Arithmetic complement acts on \(X\) by a continuous involution and interchanges winning and losing types, so the winning types are also closed. By compactness their clopen truth set is defined by a single arithmetic formula on masks. Arithmetic minimization in \(\PA\) consequently gives the least winning prefix \(P_j=2^j-1\), with \(j>0\). Its intersection with \(P_{j-1}^c\), both factors in \(U\), is a singleton. This contradicts the assumption on \(U\).

Enumerate the chosen losing masks as \(L_0,L_1,\ldots\), and put \(A_j=\bigcap_{k<j}L_k^c\) for standard \(j\), including \(A_0=Q-1\). These are winning by finite intersection. A winning submask of all of them would be disjoint from all \(L_k\), which the preceding argument excludes.
\end{proof}

The saturation and descending-mask mechanism adapts Keisler, Kunen, Miller and Leth \cite[\S 2, Proposition~2.4]{KKML}. Here the compact types are over a fixed tuple of arithmetic parameters and the winning predicate comes from definability in \((M,C)\).

\subsection{Internalization and transport to \texorpdfstring{\(\omega\)}{omega}}

\begin{lemma}[Transport of a hypothetical ultrafilter]\label{lem:trace}
If a nonprincipal ultrafilter \(U\) as above exists, \(W\) has a free ultrafilter on \(\omega\) definable by a projective formula with a real parameter.
\end{lemma}

\begin{proof}
Let \(h=n\). Use saturation over countably many parameters \(A_0,A_1,\ldots\), together with \(n\), to obtain an internal code \(d\) of a decreasing sequence of masks \((B_k)_{k\le h}\) with \(B_{\bar j}=A_j\) for every standard \(j\) and \(B_h=0\). The type is finitely satisfiable. Copy the finite initial segment ending at the last specified \(j\), hold that mask until the last position, and end with \(0\). The resulting sequence has a number code of length \((h+1)n\) bits in \(M\), since \(\PA\) provides the power at that length. Agreement at all standard positions is required of one internal code. We have \(B_0=Q-1\).

For \(i<n\) put
\[
 f(i)=\max\{k<h:\Bit(B_k,i)\}.
\]
The set of indices is arithmetically given from \(d\) and nonempty since \(B_0\) is full. Arithmetic minimization for bounded maxima in \(\PA\) defines \(f\). Since the masks decrease, \(i\in B_k\) iff \(f(i)\ge k\) for \(k<h\), including nonstandard \(k\).

For a mask \(v<2^h\) let \(S_v\) be the mask on \([n]\) given by \(\Bit(v,f(i))\). This graph of \(v\mapsto S_v\) is arithmetic with parameter \(d\), and the map preserves the Boolean operations and the unit. Let \(\tau(v)=\{j\in\omega^W:M\models\Bit(v,\bar j)\}\) be the standard trace. Every subset of \(\omega^W\) is \(\tau(v)\) for some \(v<2^h\), by realizing the type specifying its bits at all standard positions. Any finite part of this type is realized by a mask, since \(h\) is nonstandard.

If \(\tau(v)=\tau(w)\), then for each standard \(k\) the masks \(S_v,S_w\) agree on voters with \(f(i)<\bar k\); every such value of \(f(i)\) is a numeral. Therefore \(S_v\triangle S_w\subseteq B_{\bar k}\) for every standard \(k\). This disagreement is losing by Lemma~\ref{lem:descending}. Its complement is winning. Intersecting either of \(S_v,S_w\) with that complement gives the same mask, so \(S_v\in U\) iff \(S_w\in U\). It follows that
\[
 \mathcal D=\{X\subseteq\omega:\ S_v\in U
                      \text{ for some }v<2^h\text{ with }\tau(v)=X\}
\]
is well-defined on all the subsets of \(\omega^W\). The Boolean identities for traces and \(S_v\) prove the filter and exact complement-decision clauses. For the singleton \(\{j\}\) use \(v=2^{\bar j}\). Its mask \(S_v\) is disjoint from the winning \(B_{\overline{j+1}}\), so \(\{j\}\notin\mathcal D\). Thus \(\mathcal D\) is free.

For projective definability let \(T'=\operatorname{Th}(M,\bar a,h,d)\). Fix the formula in the expanded arithmetic pair expressing \(S_v\in U\), using the graph of \(v\mapsto S_v\) and the defining formula of \(U\). Call this formula \(\psi(v)\). The statement \(X\in\mathcal D\) is equivalent to the following condition on real codes. There exists an arithmetic type \(q\) over \(T'\) which contains \(v<2^h\), has \(\Bit(v,\bar j)\) in \(q\) exactly for \(j\in X\), and satisfies \(P_\psi(T',q)\). Each code condition before \(P_\psi\) is arithmetic. Lemma~\ref{lem:types} proves the asserted truth condition for a realizer over the given tuple, and saturation supplies such a realizer. Conversely any witness mask gives such a type. Thus the formula is projective with the single real parameter \(T'\), which belongs to \(W\). Its construction did not require a real code for the entire model or for the sequence of chosen realizers.
\end{proof}

The contradiction with Proposition~\ref{prop:cohen-exclusion} rules out a nonprincipal \(U\) definable in the pair for every \(n>0\). The parameter \(T'\) can depend on the ultrafilter and on the internal code. Cohen exclusion holds for every such parameter.

\subsection{The set sort and descent}

Take \(\mathcal S=\Def(M,C)\), the family of subsets of \(M\) definable in the pair by a first-order formula with a finite tuple of number parameters. This is a set in \(W\), given by the satisfaction relation of a set-sized first-order structure and the set of tuples. Membership is ordinary membership in these subsets, and extensionality holds. If a formula with only number quantifiers has set parameters \(X_1,\ldots,X_s\) in \(\mathcal S\), choose a definition of each. Substitute these definitions for membership in the parameters, renaming bound variables. Equality of two parameter sets can be translated by the universal equivalence of their definitions. Induction on the formula in the metatheory proves that its extension in the two-sorted structure is the extension of that translated formula in \((M,C)\). This gives full arithmetical comprehension, including with both sorts of parameters. The arithmetic induction in the number sort remains that of \(\PA\) in its first-order arithmetic language.

Every available ultrafilter has a trace on its mask domain definable in \((M,C)\). The preceding contradiction therefore gives \(\PU\) across every size. On the other hand, \(C\) itself is available, contains \(0\), is closed under successor, and omits every nonstandard \(N\). Such an \(N\) and \(C\) witness \(\neg\Ind\). One could use \(C\cap[N+1]\) for a bounded witness as well. This completes the construction of a model of \(\mathcal T\) in \(W\).

For descent, two-sorted first-order syntax and the axioms of \(\mathcal T\) are coded by natural numbers. The argument proves that the top Cohen condition forces the existence of a model of the ground theory so coded. If \(V\) had a proof of contradiction from \(\mathcal T\), that finite proof, including its finitely many axiom memberships, would persist in any forcing extension. Soundness contradicts the existence of the forced model. Hence \(V\models\operatorname{Con}(\mathcal T)\). First-order completeness in \(V\) gives a model, which can be chosen countable. This is an existence assertion about the theory. The model returned by completeness satisfies the axioms of \(\mathcal T\), including the existence of a set and an endpoint witnessing failure of membership induction. The particular definable family \(\Def(M,C)\), its standard-cut witness and the external saturation of \(M\) belong to the auxiliary construction in \(W\). The theory contains \(\Base+\PU+\neg\Ind\). Soundness therefore proves the non-derivability in Theorem~\ref{th:separation}.

\section{Conservation and Localized Results}\label{sec:consequences}

\subsection{Conservation and relative independence}

\begin{corollary}[Conservation over \(\PA\)]\label{cor:pa}
For each consistent complete number theory \(T\supseteq\PA\), the theory \(\mathcal T+T\) has a model. In particular \(\mathcal T\) is conservative over \(\PA\) for arithmetical sentences. In the metatheory the two theories are equiconsistent. Every model of \(\PA\) embeds elementarily into the number sort of a model of \(\mathcal T\).
\end{corollary}

\begin{proof}
Fix \(T\) in the ground universe. It is coded by a real and its syntactic consistency persists through set forcing because a finite proof uses the same natural numbers and memberships in \(T\) in the extension. In the Cohen extension carry out Section~\ref{sec:cohen} with \(M\models T\), using the saturation construction there. This gives a model of \(\mathcal T+T\) in the extension. The same descent by syntactic consistency gives a ground-universe model of \(\mathcal T+T\).

If \(\PA\nvdash\sigma\) for an arithmetical sentence \(\sigma\), complete \(\PA+\neg\sigma\) to such a \(T\). The corresponding model satisfies \(\neg\sigma\), proving conservation. A named \(E\) can be eliminated by its \(\PA\) definition. The model existence argument takes \(\operatorname{Con}(\PA)\) to \(\operatorname{Con}(\mathcal T)\) by completing \(\PA\) to a consistent \(T\). The reverse is immediate from the numerical axioms of \(\mathcal T\). Finally, for any \(M_0\models\PA\) add its elementary diagram to \(\mathcal T\). The existential closure of the conjunction of any finite subset of the diagram belongs to \(\operatorname{Th}(M_0)\), so that subset is satisfiable with \(\mathcal T\). Compactness gives the elementary embedding. The embedding may enlarge the number sort. On the standard number domain, induction for membership holds for every family of subsets, so expansion on that domain cannot give a model of \(\mathcal T\). A uniform interpretation of the set sort in \(\PA\) would be a separate assertion.
\end{proof}

\begin{corollary}[Strict separation and incomparability]\label{cor:strict}
Over \(\Base\), \(\Ar\) and \(\Co\) are equivalent and each is strictly weaker than each of \(\Lin,\WO,\WP\). There is a single model witnessing all six strict comparisons, including their three-alternative versions. Also, neither \(\PU\) nor \(\UE\) implies the other over \(\Base\).
\end{corollary}

\begin{proof}
The positive implications are Theorems~\ref{th:individual} and \ref{th:structural} and Lemma~\ref{lem:prefix}. A model of \(\mathcal T\) satisfies the two structural sentences and falsifies every individual one. By Lemma~\ref{lem:cofinal}, the failure of all three individual sentences occurs already at \(m=3\). The same model has \(\PU\) and fails \(\UE\), by the tail filter and Theorem~\ref{th:decomp}.

For the opposite direction, take a countable nonstandard \(M'\models\PA\) and the full external second sort \(\mathcal P(M')\). Its number sort can name exponentiation, and it satisfies extensionality and arithmetical comprehension. Each mask algebra is externally countable. Starting with a proper filter, enumerate its algebra in the metatheory and decide one mask at a time by adjoining the mask or its complement and closing under the filter operations. If both choices made the filter improper, some two previous filter members, one disjoint from each side, would have empty intersection. Thus at each stage one can keep a proper filter, and the union is an ultrafilter. It is available in the full second sort, so \(\UE\) holds. The standard cut is available and gives the filter of Lemma~\ref{lem:tail}. An extension of this particular filter lacks a singleton. Hence \(\PU\) fails.
\end{proof}

\begin{proposition}[The base with filter extension]\label{prop:extension-base}
Each equivalent sentence of Theorem~\ref{th:decomp} is independent of \(\Base+\UE\). The theories \(\Base+\UE\) and \(\Base+\UE+\Ind\) are conservative over \(\EA\) for number sentences.
\end{proposition}

\begin{proof}
The standard full model satisfies \(\Ind\) and \(\UE\). The nonstandard full model of Corollary~\ref{cor:strict} satisfies \(\UE\) and fails \(\Ind\). Thus every indicated sentence is independent of this base.

For conservation let \(M\models\EA\) be arbitrary. For its set sort take every subset of \(M\) defined there by a bounded number formula with numerical parameters. Substitution of definitions for fixed set parameters gives a bounded number formula for each instance of bounded comprehension. Any equality between those parameters can be replaced by its truth value for the fixed assignment. Thus the expansion satisfies the comprehension scheme. The induction sentence reduces, for each fixed set, to number induction for its bounded definition. Theorem~\ref{th:decomp} then gives \(\UE\). Every model of the numerical base can therefore be expanded to the stronger of the stated extensions, which proves both conservation claims by completeness.
\end{proof}

\subsection{Guarded versions}

Write \(\ArLoc,\CoLoc,\LinLoc,\WOLoc,\WPLoc\) for the sentences of Section~\ref{sec:base} with profile bound \(b\) guarded by \(\Pow(nm^2,b)\). A size is tested at all witnesses of the guard. For filters use \(\Pow(n,Q)\), and for induction to endpoint \(N\) use \(\Pow(N,Z)\).

\begin{theorem}[Localization]\label{th:local}
Over \(\BaseZ\) the following equivalences hold:
\[
 \ArLoc\ \longleftrightarrow\ \PU_{\loc}\ \longleftrightarrow\ \CoLoc,
 \qquad
 \IndLoc\ \longleftrightarrow\
         (\PU_{\loc}\land\UE_{\loc}).
\]
Each of \(\LinLoc,\WOLoc,\WPLoc\) is equivalent to \(\IndLoc\). All the electoral equivalences hold with exactly three alternatives. There is a model of \(\BaseZ+\PU_{\loc}+\neg\IndLoc\) with numerical \(\PA\) and arithmetical comprehension. The strict comparisons and incomparability in Corollary~\ref{cor:strict} hold for the corresponding local sentences. Over \(\BaseZ+\UE_{\loc}\), the five local electoral sentences, \(\PU_{\loc}\), and \(\IndLoc\) are equivalent, and each is independent of this base. The latter base, with or without \(\IndLoc\), is conservative over \(I\Delta_0\) for number sentences.
\end{theorem}

\begin{proof}
In \(I\Delta_0\) the partial graph in Appendix~\ref{app:pow} is functional and has the successor, downward closure and product laws for existing powers. From \(\Pow(nm^2,b)\) we obtain the powers at lengths \(n\) and \(m\), since each is at most \(nm^2\), and all smaller powers needed for positions, prefixes and singletons. Lemma~\ref{lem:bits} requires only the power at the length of each code constructed. Polarizations, elevations, hybrids and refinements have length \(nm^2\). Electorate masks and menu masks have lengths \(n\) and \(m\). Rule graphs formed by comprehension use polynomial address bounds in \(b,m\), since quantifying over the graph's addresses does not require coding them all by one number. These resources suffice for the forward uses of the structural reductions. For the reversal from a nonprincipal ultrafilter with guard \(\Pow(n,Q)\), take \(m=3\). The guard \(\Pow(9n,Q^9)\) follows by eight applications of the product law to the given power.

The induction matrices for prefix search, outcome transport and refinement have endpoint \(n\), as shown in Lemmas~\ref{lem:prefix}, \ref{lem:transport} and \ref{lem:weak}. Its power is supplied by the profile guard, or by the mask guard for prefix search. The reversal from a cut with guard \(\Pow(N,Z)\) uses \(m=3\) and \(\Pow(9N,Z^9)\). The three possible row maxima and the three cofinality thresholds are checked by fixed finite arguments. This proves the local individual characterizations. The tail filter needs just \(\Pow(N,Z)\). The common-voter argument in Lemma~\ref{lem:common} uses induction up to \(n\), with the mask variable bounded by the witness \(Q\). This proves local decomposition without a power at \(Q\).

In any \(\PA\) number sort the partial graph is total and agrees with its exponentiation, by Appendix~\ref{app:pow} (or its agreement in the definitional extension by \(E\)). Thus the reduct of a model of \(\mathcal T\) to the non-exponentiation language satisfies \(\PU_{\loc}\). For its failing induction witness \(X,N\), the power at \(N\) exists, so the reduct fails \(\IndLoc\). Its three-alternative profile guard exists at the same \(N\). The full nonstandard model in Corollary~\ref{cor:strict} can also be reduced this way, giving \(\UE_{\loc}+\neg\PU_{\loc}\). It and the standard full model give the two sides of independence over \(\BaseZ+\UE_{\loc}\). Finally, for arbitrary \(M\models I\Delta_0\), expand by all numerically bounded definable sets as in Proposition~\ref{prop:extension-base}. The partial power predicate is itself bounded. Substitution preserves the bounded formulas, giving local induction and extension in the expansion. This proves the local conservations.
\end{proof}

\section{Discussion}\label{sec:discussion}

\subsection{Representation and induction}

The logical comparison here is between universal sentences about the same kind of internal electorate, with a different strategyproofness condition on the choice rules. The relational welfare and coalitional choice principles depend only on whether the set sort contains a nonprincipal ultrafilter. Individual strategyproofness can still admit a non-dictatorial rule when all available ultrafilters are principal. The cofinal selector uses thresholds in an available cut, and its defining tests require neither a single mask of the cut nor an ultrafilter extending its tail filter. This also accounts for the role of \(\UE\) in recovering the equivalences.

The companion articles \cite{CalderonArrow,CalderonGS} code profiles with the address \(im^2+am+c\), equivalently \((im+a)m+c\), and choose \(b=2^{nm^2}\). A welfare table reads the bit \(m^2p+am+c\), and a resolute choice table reads the bit \(mp+a\). Thus the numerical objects bounded by \(2^{m^2b}\) and \(2^{mb}\) carry all table queries, respectively. In this setting bounded induction on the first winning prefix, or along the mixed profiles, reads only bits of numbers. The relation graphs here use sets of pair or triple addresses. The base gives bounded comprehension for those addresses, while Proposition~\ref{prop:setcoding} identifies the additional induction principle that guarantees a number code for every bounded portion of an available set. With local guards one can perform the profile and mask constructions even without a power at a full table length. The elementary-arithmetic provability results for number-coded tables and the separation for universal quantification over relation graphs concern these respective representations.

\subsection{Comparison with antecedents}

Eastaugh's analysis \cite{Eastaugh} builds the decisive ultrafilter over \(\mathsf{RCA}_0\) for countable societies with indexed coalitions and profiles. It gives a proof of the first-order finite Arrow assertion in primitive recursive arithmetic, and characterizes a countable Fishburn possibility principle by arithmetical comprehension. The strategic-voting seminar \cite[slides~21--33]{EastaughLeeds} treats coalitional representation and relates countably infinite possibility principles to \(\mathsf{ACA}_0\). For countable societies, the seminar proves in \(\mathsf{RCA}_0\) that a Pareto, individually strategyproof choice function is strategyproof against finite coalitions \cite[slide~29]{EastaughLeeds}. That base has induction with set parameters. The present quantified statements range over internal intervals and use bounded comprehension with a number-only induction base. Their individual reversal supplies the induction that the row-by-row implications need in that setting. Results for unbounded infinite electorates and uniformly indexed societies address corresponding but differently quantified principles. The classical unification through pairwise justifiability in \cite{BarberaEtAl} relates the two impossibilities through conditions on choice correspondences. Our comparison concerns the strength of the corresponding universal sentences in the two-sorted bases.

The literature on ultrafilters in arithmetic includes Kirby \cite{Kirby} and Clote \cite{Clote}, where filters on definable sets relate to types and to properties of cuts. The algebras used here are specifically the mask algebras for internal intervals. In the model theorem, definability in an expansion by the standard cut specifies availability. Keisler, Kunen, Miller and Leth \cite[Proposition~2.4]{KKML} give the antecedent mechanism for descending hyperfinite families. Schilhan \cite{SchilhanThesis} supplies a direct antecedent for the ambient exclusion. Our conclusion is the existence and numerical conservation of the specified Henkin theory and its electoral consequences. It uses no determination of existence for all countably determined ultrafilters in the hyperfinite setting.

The separation uses a nonstandard electorate and already works for the fixed alternative set \([3]\). At each fixed positive standard electorate size, the finite prefix argument uses only a fixed number of masks, and transport by rows consists of a fixed number of steps. The separation concerns the statements uniform in the size of the electorate, over the respective bases. The weak-order variant for coalitions and different domains or representations of rules would require their own analysis.

\looseness=-1
A complementary argument in a product random extension recovers an arithmetic definition for an additive character on a mask group that is initially defined with the standard cut. Panetta's work \cite{Panetta} on nonprincipal ultrafilters on internal subsets of hyperfinite sets treats Loeb measurability and provides context for the measure-based route. The recovery argument starts with definability in the pair and works for additive characters. The model theorem in this article uses the projective obstruction specifically for ultrafilters.

\begin{samepage}
\section*{Use of generative AI}
Generative AI (ChatGPT) was used to assist with mathematical development and reconstruction of arguments, drafting and revision of the exposition, and bibliographic search and checking. The author is responsible for the mathematical claims, proofs, citations, and wording.

\end{samepage}

\appendix
\section{A bounded graph for partial exponentiation}\label{app:pow}

Here are a bounded formula in \(I\Delta_0\) for \(\Pow(h,Z)\) and the proofs of the properties used in localization. The construction uses blocks of increasing size, as in the bounded treatment of exponentiation discussed by Buss \cite[\S 1.2(j)]{Buss}; see also Pudl\'ak \cite{Pudlak}. All divisions below are divisions with remainder. For \(v\) divided by \(a>0\), choose the largest \(q\le v\) with \(aq\le v\) by bounded numerical minimization. Its remainder is \(<a\). Quotient and remainder notation in formulas therefore expands using bounded number quantifiers.

\subsection{Powers as values and the marks}

Let \(P_2(u)\) mean that \(u\ge1\) and no odd divisor greater than one divides \(u\). We first give elementary properties in \(I\Delta_0\). If \(u>1\) satisfies \(P_2\) it is even, and its half satisfies \(P_2\). If \(P_2(w)\), then \(P_2(2w)\), since a quotient of \(2w\) by an odd divisor is even, so that divisor divides \(w\). Every positive divisor and quotient from a division without remainder of a \(P_2\)-value also satisfies \(P_2\). If \(u\le v\) satisfy \(P_2\), then \(u\mid v\). For this last property, strongly induct on \(v\) over all \(u\le v\). For \(u>1\), divide both by two and apply the induction hypothesis to their halves. In particular there is no \(P_2\)-value strictly between \(u\) and \(2u\) when \(P_2(u)\). The product of two \(P_2\)-values satisfies \(P_2\) by strong induction on the second factor, halving it if it is greater than one. These matrices are bounded number formulas.

For \(u>0\) let \(b(a,u)\) mean that the quotient of \(a\) by \(u\) is odd. Define \(\operatorname{Mar}(a)\) by
\[
 \neg b(a,1)\land b(a,2)\land
 \forall v\le a\bigl[(P_2(v)\land v>2)\to
 (b(a,v)\leftrightarrow
     \exists w\le v(P_2(w)\land w^2=v\land b(a,w)))\bigr].
\]
Define a \emph{mark} \(D(u)\) by
\[
 P_2(u)\land \exists a<2u\,(u\le a\land\operatorname{Mar}(a)\land b(a,u)).
\]
The first mark is \(2\), witnessed by \(a=2\). If \(b(a,v)\) holds at a \(P_2\)-value \(v\) in such a witness, taking the remainder modulo \(2v\) preserves every bit at \(P_2\)-values up to \(v\), since \(2w\mid 2v\) for each such \(w\). It preserves the defining mark pattern below that remainder and is at least \(v\). Thus it witnesses \(D(v)\). In particular a mark \(u>2\) is the square of a smaller mark.

If \(v<u\) are marks, then \(v^2\le u\). Strongly induct on \(u\) with \(v<u\) bounded in the induction assertion. For \(u>2\) let \(u=w^2\) for a smaller mark \(w\). When \(v\le w\) the claim holds. Otherwise \(v=j^2\) with \(j<w\) a mark. Apply the hypothesis at \(w\) to get \(v=j^2\le w\), a contradiction. Conversely, from a witness \(a<2u\) for \(D(u)\), form \(a+u^2\). This preserves all bits at \(P_2\)-values below \(u^2\) and adds the bit at \(u^2\). There are no \(P_2\)-values in \((u^2,2u^2)\). Any value strictly between \(u\) and \(u^2\) cannot be the square of a smaller mark, since every mark \(w<u\) satisfies \(w^2\le u\) and \(u^2\) is the square of \(u\). The bit pattern thus witnesses \(D(u^2)\). Consecutive marks are \(u,u^2\). For \(Z\ge2\) take the largest mark \(u\le Z\), by bounded minimization, to obtain a mark \(U=u^2\) with \(Z<U\le Z^2\). For \(Z=1\), use \(U=2\).

\subsection{Certificates and their bounded verification}

For a mark \(U\), a certificate consists of three integers \(b,c,d<U^2\). For a mark \(u\le U\) their respective digits \(b_u,c_u,z_u\) are the remainders modulo \(u\) of the quotients by \(u\). Require \((b_2,c_2,z_2)=(1,0,1)\) and, at each mark \(u<U\), require
\[
 b_{u^2}=2b_u,\qquad
 (c_{u^2},z_{u^2})=(c_u,z_u)
       \ \text{or}\ (c_u+b_u,uz_u).
\]
Here the choice is between the two indicated pairs, with the condition on \(b_{u^2}\) in either case. Define
\begin{align*}
 \Pow(h,Z)\ \equiv\ &Z\ge1\ \land\
 \exists U\le(Z+1)^2\,\exists b,c,d<U^2\,\bigl(D(U)\land Z<U\\
 &{}\land \text{these certificate clauses}
             \land(c_U,z_U)=(h,Z)\bigr).
\end{align*}
The universal quantifier for the recursive clauses is bounded by \(U\). Each digit test has bounds from the quotients, remainders and products of the displayed numbers, so the entire formula is bounded.

For each mark \(U\), all certificates have the same \(b_U=w_U\), with \(1\le w_U<U\). Their possible pairs \((c_U,z_U)\) form an increasing bijection between \([w_U]\) and the \(P_2\)-values \(<U\). Prove this by strong numerical induction on \(U\). All quantification over possible pairs is bounded by \(U\) and over certificates by \(U^2\). At \(U=2\) the pair is \((0,1)\), with \(b_U=1\); the codes \(2,0,2\) witness it. For \(U=u^2\) restrict a certificate to the earlier mark \(u\) by taking the three remainders modulo \(u^2\). Each earlier digit remains unchanged because its divisor times its radix divides \(u^2\). Conversely a code \(a<u^2\) extends to \(a+u^2e<(u^2)^2\) for any desired new digit \(e<u^2\). Thus the branches of the recurrence exhaust the possible pairs at \(u^2\). The first branch maps indices \(<w_u\) to the old \(P_2\)-values \(<u\). The second maps the next \(w_u\) indices to exactly the \(P_2\)-values in \([u,u^2)\). Each is uniquely \(u\) times a \(P_2\)-value \(<u\), by divisibility and the property of quotients above. Each branch is increasing and their ranges are ordered. The digit \(b_{u^2}=2w_u\) is \(<u^2\). The construction extends all the required witnesses within the bounds of the induction.

The bijections agree on common \(P_2\)-values. For \(D(v),D(U)\) with \(v<U=u^2\), we have \(v\le u\). A value \(Z<v\) belongs to the first branch for \(U\), and induction at \(u\) proves agreement with the bijection for \(v\). The same bounding of certificates gives the bounded induction for this agreement. Each \(P_2\)-value \(Z\) can use a mark \(U>Z\) within \((Z+1)^2\) as above. Accordingly \(\Pow\) gives a partial increasing enumeration, with uniqueness of value and of index wherever defined. Comparing witnesses at the larger mark makes the order and uniqueness independent of the choice of certificate mark.

\subsection{The power laws}

The first pair is \((0,1)\). Since successive \(P_2\)-values are \(Z,2Z\), a common mark above them and the increasing bijection show that \(\Pow(h,Z)\) implies \(\Pow(h+1,2Z)\). For \(h+1\) in the domain with value \(Z\) we have \(Z>1\). Its half is the preceding \(P_2\)-value, so \(\Pow(h,Z/2)\). Downward closure, with witnesses bounded by the original \(Z\), follows by bounded induction from this predecessor law. For \(k\le h\), require \(\exists j\le h\,\exists e\le Z(j+k=h\land\Pow(j,e))\).

Given \(\Pow(r,x)\) and \(\Pow(s,y)\), apply bounded induction up to \(s\) to
\[
 \exists v\le y\,\exists z\le xy
       \bigl(\Pow(k,v)\land \Pow(r+k,z)\land z=xv\bigr).
\]
Use \(v=1\), \(z=x\) initially. At \(k<s\), downward closure and uniqueness show the successor of \(v\) is at most \(y\). The recurrence gives \(2z=x(2v)\), still at most \(xy\). Thus \(\Pow(r+s,xy)\). The order laws, the bound \(2^j\ge j+1\) on the domain, and divisibility at lower indices follow by monotonicity, induction below an existing witness, and the product law.

In \(\EA\), bounded numerical induction using the recurrence gives \(\Pow(h,E(h))\) for all \(h\), so functionality identifies the two graphs. This also proves agreement throughout the number sort of any model of \(\PA\) expanded definitionally by exponentiation. In \(I\Delta_0\) all the arguments above used bounded formulas in the language without \(E\); an assertion of total exponentiation is unnecessary for the guarded conclusions.

\begingroup
\small
\let\standardbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \standardbibliography{#1}%
  \setlength{\itemsep}{2pt plus 1pt}%
}
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}